\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[affil-it]{authblk}
\usepackage[
  backend=biber,style=alphabetic,sorting=nyt,maxnames=99,giveninits=true,
  doi=true,url=false,isbn=false,eprint=true
]{biblatex}
\AtBeginBibliography{\rightskip=0pt plus 1.5em\relax}
\DeclareFieldFormat{doi}{\mkbibacro{DOI}\addcolon\space\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={Weak sign arcs and global regularity for periodic De Gregorio flows},
  pdfauthor={Zhenyu Sun},
  pdfkeywords={De Gregorio equation, global regularity, continuation criteria, Fisher information, Hilbert transform}
}
\allowdisplaybreaks[2]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\T}{\mathbb{T}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cD}{\mathcal{D}}
\DeclareMathOperator{\sg}{sgn}
\DeclareMathOperator{\pv}{p.v.}

\title{Weak sign arcs and global regularity\\for periodic De Gregorio flows}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove global regularity in both time directions for the periodic De Gregorio equation. We consider smooth vorticity that is odd with at most one sign change on a half-period starting at the symmetry point, or has mean zero and opposite weak signs on two complementary arcs of arbitrary lengths. Zeros may accumulate or fill intervals. For odd data, truncated moments and a reflected kernel estimate control the finite part of the Fisher information. For finitely many alternating weak sign arcs and arbitrary mean, we characterize continuation by time integrability of either the absolute strain or a maximal average of absolute vorticity at downward transitions. Each averaging radius is at least one thirty-second of the shorter adjacent arc length. At a finite maximal time the integral of the maximal average grows at least logarithmically.
\end{abstract}
\tableofcontents

\section{Introduction and main results}\label{sec:intro}

The periodic De Gregorio equation~\cite{DG} transports vorticity along a flow whose strain is the Hilbert transform of the vorticity. On~$\T=\R/(2\pi\mathbb Z)$ we write it as
\begin{equation}\label{dg}
 \omega_t+u\omega_x=q\omega,\qquad q=u_x=H\omega,\qquad
 \int_\T u(t,x)\,dx=0\,,
\end{equation}
where
\begin{equation*}
 Hw(x)=\frac1{2\pi}\pv\int_\T w(y)\cot\frac{x-y}{2}\,dy\,.
\end{equation*}
All vorticities are real and all solutions are classical. Arcs are oriented in the direction of increasing~$x$. A function has a \emph{weak sign} on an arc if it is everywhere nonnegative or everywhere nonpositive there. An interior zero on such an arc is called a \emph{contact}. Contacts may accumulate or fill intervals.

The flow~$X$ defined by~$X_t(t,\alpha)=u(t,X(t,\alpha))$ and~$X(0,\alpha)=\alpha$ preserves the sign of the vorticity at each label. Which of the transported zeros must we monitor to continue a smooth solution? We call a transition from a nonnegative arc to a nonpositive one \emph{downward}, and the reverse transition \emph{upward}. For mean-zero vorticity a downward transition is a local minimum of a periodic primitive of~$-\omega$.

An interior contact can have larger strain than a downward transition, as the example in Section~\ref{application} shows. Nevertheless, for any finite partition into alternating weak sign arcs, it suffices to control the strain at the downward transitions. We first describe two settings in which we can prove global regularity. In the first, reflection fixes two downward transitions separately, and the corresponding local minima may have different values.

\begin{theorem}[Two fixed downward transitions]\label{main}
Let~$\omega_0\in C^\infty(\T)$ be odd. Suppose there is a point~$b_0\in(0,\pi)$ such that
\begin{equation}\label{class}
 \omega_0(x)\le0\quad(0<x<b_0),\qquad
 \omega_0(x)\ge0\quad(b_0<x<\pi)\,.
\end{equation}
Then~\eqref{dg} has a unique smooth solution for all~$t\ge0$.
\end{theorem}

Oddness fixes~$0$ and~$\pi$ individually. Theorem~\ref{main} imposes no further restriction on the slopes or strains at zeros. For example, take
\begin{equation*}
 \omega_0(x)=-\sin x\,(\cos x-\cos b_0)\,g(\cos x),
 \qquad g\in C^\infty([-1,1]),\quad g\ge0\,.
\end{equation*}
For~$g>0$ all four zeros are simple. Let~$q_0=H\omega_0$ and~$f_0'=-\omega_0$. For~$b_0=\pi/2$ take the linear weight~$g(s)=2+\eta s$ with~$|\eta|<2$. Then
\begin{equation*}
 q_0(0)=1+\eta/2,\qquad q_0(\pi)=1-\eta/2,\qquad
 f_0(\pi)-f_0(0)=2\eta/3\,.
\end{equation*}
Thus either minimum can lie above the other even when both strains are close to one.

For mean-zero vorticity with two sign arcs, the unique downward endpoint minimizes the periodic primitive of~$-\omega$. No symmetry is needed.

\begin{theorem}[Two complementary weak sign arcs]\label{global}
Let $\omega_0\in C^\infty(\T)$ have mean zero. Suppose there are distinct~$a,b\in\T$ with
\begin{equation}\label{weak}
 \omega_0\le0\quad\text{on }(a,b),\qquad
 \omega_0\ge0\quad\text{on }(b,a)\,.
\end{equation}
Then~\eqref{dg} has a unique solution in~$C^\infty(\R\times\T)$.
\end{theorem}

\begin{corollary}[Both orientations for odd data]\label{both}
Let~$\omega_0\in C^\infty(\T)$ be odd about~$x_0$. Suppose that on~$(x_0,x_0+\pi)$ it has one weak sign or admits a partition into two arcs of opposite weak signs, in either order. Then its solution is smooth for all real times.
\end{corollary}

For the orientation opposite to~\eqref{class}, reflection interchanges the two downward transitions. The primitive then takes the same value at both points. Section~\ref{application} uses this observation and the symmetry~$\omega(t,x)\mapsto-\omega(-t,x)$ to complete the proof of Corollary~\ref{both}.

\subsection{Continuation for a finite sign partition}
Fix a partition into finitely many consecutive arcs of alternating weak signs and transport the endpoints by~$X$. Write~$Z_-$ and~$Z_+$ for the downward and upward endpoints, respectively. If an endpoint lies in a zero interval, its designation is fixed by the signs assigned to the adjacent arcs. Write~$32d_z$ for the shorter of the two arc lengths meeting at~$z$. Define
\begin{equation}\label{intro:average}
 L_-(t)=1+\max_{z\in Z_-}\ \sup_{d_z\le r\le\pi}
           \frac1r\int_{B(z,r)}|\omega(t,x)|\,dx\,,
\end{equation}
where~$B(z,r)$ is a ball in the circle metric and all endpoints and lengths are evaluated at~$t$.

Theorems~\ref{geom:theorem} and~\ref{thm} show that, for a smooth solution on~$[0,T)$ with~$T<\infty$ and arbitrary mean, each of
\begin{equation*}
 \int_0^T L_-(t)\,dt<\infty,\qquad
 \int_0^T\sum_{z\in Z_-}|q(t,z)|\,dt<\infty
\end{equation*}
is equivalent to smooth continuation past~$T$. At a finite maximal time, $\int_0^t L_-(s)\,ds$ is bounded below by~$c_1\log(1/(T-t))-C_1$. Neither criterion requires tracking any interior contact. When all zeros are simple and finite in number, the second criterion is precisely the one proposed by Chen~\cite[Section~7, (7.1)]{Chen}.

\subsection{Previous results and proof strategy}
For odd data of one weak sign on a half-period, Chen~\cite[Theorem~2]{Chen} proved global existence under an origin bound and a weighted integrability condition on the derivative. For smooth data in this class the weighted integral is finite. Indeed, in our coordinates its integrand is proportional to~$\sin x\,|\omega_0'(x)|^2/|\omega_0(x)|$. The estimate for nonnegative functions in Lemma~\ref{coerc} applies at contacts and degenerate endpoints, and~$\sin x$ cancels the singularity at a simple endpoint. Hou, Qin and Song~\cite[Theorem~1.4]{HQS} treated the generalized equation. At the De Gregorio parameter their theorem covers smooth odd data nonpositive on~$(0,\pi)$ with nonpositive strain at every interior zero. Corollary~\ref{both} permits one sign change in~$(0,\pi)$.

For mean-zero data without symmetry, Sun~\cite[Theorem~1.1]{Sun} proved forward global regularity when precisely one zero has positive strain. In Theorem~\ref{global} interior contacts may also have positive strain, even larger than the strain at the downward transition. We give an example in Section~\ref{application}. Both global arguments use the static moment estimate~\cite[Proposition~5.5, (47)]{Sun}. This estimate applies at a global minimum of the primitive, regardless of the strains at other zeros.

Under~\eqref{class}, the moment estimate at a global minimum gives no direct control at the higher local minimum. To apply the estimate at both fixed endpoints, we truncate the vorticity at the moving upward transitions. The exterior field contributes with a favorable sign, and the truncated moments bound the mass of a shrinking arc (Section~\ref{sec:moment}). The Fisher information diverges logarithmically at a simple crossing. The derivative of its finite part contains a nonnegative interaction across the upward transition. Sections~\ref{sec:real} and~\ref{sec:image} compare this interaction and its reflection with the derivative of a localized moment. The resulting estimate remains uniform as the moving transition approaches either axis. Sections~\ref{sec:fisher} and~\ref{sec:close} use it to prove Theorem~\ref{main}.

For a general partition we let the localization radius follow the shorter adjacent arc. This choice cancels a linear velocity term in the derivative of the cutoff and yields the criterion for averages in Section~\ref{geom:section}. Section~\ref{strain:section} uses a Fourier representation of the pressure to control velocity increments and deduce the strain criterion. In Section~\ref{application} the strain at a persistent global minimum is bounded by a moment estimate, which gives Theorem~\ref{global}.

\paragraph{Local theory and normalization.}
We use local well-posedness in~$H^1$ and persistence of higher Sobolev regularity~\cite[Proposition~3.1]{HQS}. See also~\cite[Section~2.6]{JSS}. In~\cite{HQS} the velocity vanishes at the origin. For a smooth shift with~$s(0)=0$, the transformation
\begin{equation*}
 \widetilde\omega(t,x)=\omega(t,x+s(t)),\qquad
 \widetilde u(t,x)=u(t,x+s(t))-s'(t)
\end{equation*}
preserves the evolution and the strain relation. Taking~$s'$ to be the spatial mean of~$u$ gives~\eqref{dg}. Conversely, taking~$s'=u(t,s)$ gives~$\widetilde u(t,0)=0$. Translations preserve Sobolev norms. In particular, a uniform~$H^3$ bound gives a common lower bound on the lifespan for solutions restarted at any regular time, regardless of the mean vorticity.

\section{Truncated moments and short arcs}\label{sec:moment}

The mass of a shrinking sign arc enters the estimate for the reflected kernel in Lemma~\ref{X}. We estimate that mass by a family of moments centered at the fixed end of the arc. After truncation, the negative of the retained vorticity has a primitive that attains its global minimum at the fixed end even when the two local minima of the original primitive have different values.

Throughout Sections~\ref{sec:moment}--\ref{sec:close} we assume~\eqref{class} and oddness. Let the solution be smooth on~$[0,T)$, where~$T<\infty$. Constants may depend on the initial datum, the chosen partition and~$T$. Uniqueness preserves the oddness of~$\omega$ and~$u$. Along the flow we have
\begin{equation*}
 \omega(t,X(t,\alpha))=\omega_0(\alpha)X_\alpha(t,\alpha),
 \qquad (\partial_t+u\partial_x)\omega_x=\omega q_x\,.
\end{equation*}
The axes~$0$ and~$\pi$ are fixed, and~$b=X(t,b_0)$ stays in~$(0,\pi)$. The signs on the two arcs persist, and the slopes at all three endpoints are constant. Write~$w=\omega(t,\cdot)$.

\begin{proposition}\label{mass}
There is a constant~$C$ such that~$\int_0^\pi |w(x)|\,dx\le C$ on~$[0,T)$. Moreover,
\begin{equation}\label{short}
 \int_0^b |w(x)|\,dx\le C b^2\log(e/b)\qquad(0<b\le 1/2)\,.
\end{equation}
If~$\pi-b\le1/2$, then~$\int_b^\pi |w(x)|\,dx\le C(\pi-b)^2\log(e/(\pi-b))$.
\end{proposition}
\begin{proof}
Write $w_1=w\mathbf1_{(-b,b)}$,~$w_2=w-w_1$ on~$(-\pi,\pi)$,~$q_j=Hw_j$, and~$U_j'=q_j$,~$U_j(0)=0$. Thus~$u=U_1+U_2$ by oddness. For~$3/2\le p<2$ set~$n=-w$ on~$(0,b)$ and
\begin{equation*}
 m=\int_0^b n,\qquad Q_p=2\int_0^b n(x)\cot^p(x/2)\,dx,
 \qquad \pi q_1(0)=\int_0^b n(x)\cot(x/2)\,dx\,.
\end{equation*}
For~$0<x<b$,
\begin{equation*}
 q_2(x)=-\frac1\pi\int_b^\pi \frac{w(y)\sin y}{\cos x-\cos y}\,dy\le0\,.
\end{equation*}
For fixed~$y>b$ the derivative of $\sin x/(\cos x-\cos y)$ is at least $1/(\cos x-\cos y)$, as the difference has numerator $(1-\cos x)(1+\cos y)$. Thus $U_2(x)\ge\sin x\,q_2(x)$. Integration by parts shows that the contribution of~$w_2$ to~$Q_p'$ is
\begin{equation*}
 2\int_0^b n(x)\cot^p(x/2)
 \left(2q_2(x)-\frac{p U_2(x)}{\sin x}\right)dx\le0\qquad (3/2\le p<2)\,.
\end{equation*}
Indeed, the expression in parentheses is at most~$(2-p)q_2(x)$. The boundary terms vanish since~$w(b)=0$,~$n(x)=O(x)$ and~$U_2(x)=O(x)$ at zero. The term from~$b'(t)$ vanishes.

For the contribution of~$w_1$ we use the static inequality in~\cite[Proposition~5.5, (47)]{Sun}. It estimates the same moment evaluated on~$q_1w_1-U_1w_1'$. The profile~$w_1$ has mean zero, vanishes at zero and satisfies~$0\le-\int_0^x w_1\le m$, with equality in the upper bound at~$b$.

To justify the application at the corners~$\pm b$, multiply~$w_1$ by smooth even cutoffs in~$[0,1]$ that vanish near the endpoints and equal one outside layers of width~$\eta$ inside the arc. These cutoffs preserve oddness and the weak sign on each half of the arc. The primitive of the negative of each truncated profile still has its minimum at zero and its maximum at~$b$. The cutoff derivatives are~$O(\eta^{-1})$. Since~$w(\pm b)=0$, the error in~$H^1$ is~$O(\sqrt\eta)$ at each fixed time. The Hilbert transforms converge in~$H^1$ and the velocities converge in~$C^1$. Near zero the profile is unchanged and each velocity vanishes at zero, so the differentiated integrands are bounded by~$C|x|^{1-p}$ for fixed~$p$. Away from zero, convergence in~$H^1$ suffices. The primitive maxima converge to~$m$. Passing to the limit and adding the nonpositive exterior contribution gives
\begin{equation}\label{moment}
 Q_p'\le C_1(2-p)(m^2+Q_p^2)\,.
\end{equation}
The constant~$C_1$ is independent of~$b$ and~$p$.

The mass satisfies $m'=2\int_0^b n(q_1+q_2)$. Skew-adjointness cancels the interaction on the same side, giving
\begin{equation*}
 m'\le\frac1\pi\iint_{(0,b)^2} n(x)n(y)\cot\frac{x+y}{2}\,dx\,dy
 \le q_1(0)m-\frac{m^2}{\pi}\,.
\end{equation*}
In fact, for~$r=\cot(x/2)$ and~$s=\cot(y/2)$ the gap is
\begin{equation*}
 \frac{r+s}{2}-\frac{rs-1}{r+s}=1+\frac{(r-1)^2+(s-1)^2}{2(r+s)}\,.
\end{equation*}
H\"older's inequality gives~$\pi q_1(0)\le(Q_p/2)^{1/p}m^{1-1/p}$. Young's inequality now yields~$m'\le-c_0m^2+C_0 Q_p^2$ with constants uniform in~$p$. Set~$\delta=2-p$ and fix~$\lambda>C_1/c_0$. Combining this bound with~\eqref{moment} gives
\begin{equation*}
 H_p=Q_p+\lambda\delta m,\qquad H_p'\le C_*\delta H_p^2\,.
\end{equation*}
At a fixed regular time~$t_0$, the expansion~$n(x)=\gamma x+O_{t_0}(x^2)$ with~$\gamma=-\omega_0'(0)\ge0$ gives~$\delta H_p(t_0)\to8\gamma$ as~$p\uparrow2$. Choose~$t_0<T$ so that~$2C_*(8\gamma+1)(T-t_0)<1$. Then~$\delta H_p(t_0)\le8\gamma+1$ for all sufficiently small~$\delta>0$. Scalar comparison gives~$H_p(t)\le2H_p(t_0)\le C/\delta$ for~$t_0\le t<T$. Smoothness gives the same bound on~$[0,t_0]$.

Fixing one such~$p$ bounds~$m$. For small~$b$, the inequality~$\cot(b/2)\ge1/b$ gives~$m\le Cb^p/{(2-p)}$. Take~$2-p=1/\log(e/b)$ for sufficiently small~$b$ and use the uniform mass bound for the rest of the range in~\eqref{short}. Translation by~$\pi$ replaces~$w(x)$ by~$-w(\pi-x)$ and~$b$ by~$\pi-b$, giving the other estimate.
\end{proof}

\section{The real-line quadratic comparison}\label{sec:real}

Near an upward transition the derivative of the Fisher information contains a nonnegative interaction between the two sides. A moment with weight~$x^{-2}$ controls this interaction. We need a quantitative remainder in the comparison to control the additional term produced by reflection.

Let~$v\in C_c^\infty(\R)$ be real with~$v(0)=0$. We define both quadratic forms for either orientation of the transition. For~$x>0$ write~$p(x)=v(x)$ and~$n(x)=-v(-x)$. On the line set
\begin{equation*}
 h=H_{\R}v,\quad V(x)=\frac1\pi\int_\R v(y)\log\frac{|x-y|}{|y|}\,dy\,.
\end{equation*}
Here~$H_\R$ has kernel~$1/(\pi x)$, so~$V'=h$ and~$V(0)=0$. Define
\begin{align}
 I(v)&=2\int_\R \sg(x)v'(x)H_\R v'(x)\,dx\,,\label{I}\\
 J(v)&=\int_\R \frac{\sg(x)}{x^2}
 \big[(h(x)-h(0))v(x)-(V(x)-xh(0))v'(x)\big]\,dx\,.\label{J}
\end{align}
Both expressions converge. Removing the linear subtraction in~\eqref{J} gives a convergent integral of value~$J(v)+2v'(0)h(0)$. This follows by integrating the derivative of~$v(x)/x$ on the two half-lines. This term contributes to the endpoint flux in Section~\ref{sec:close}.

For~$x=e^t$ introduce the rescaled primitives
\begin{equation*}
 F(t)=x^{-3/2}\int_0^x p(y)\,dy,\qquad
 G(t)=x^{-3/2}\int_0^x n(y)\,dy\,.
\end{equation*}
Both belong to~$H^1(\R)$ and decay exponentially at both ends. Define the quadratic form
\begin{equation*}
 \cD(F)=\iint_{\R^2}(F(t)-F(u))^2 L(t-u)\,dt\,du,\qquad
 L(z)=\frac{\cosh(z/2)}{4\sinh^2(z/2)}\,.
\end{equation*}

\begin{lemma}\label{comparison}
Suppose~$xv(x)\ge0$ for every~$x\in\R$. For~$c=99/100$ and~$\alpha=3/4$ one has
\begin{equation}\label{reserve}
 \pi(I(v)-cJ(v))\le-\alpha\cD(F)\,.
\end{equation}
The estimate also holds for compactly supported Lipschitz profiles that are smooth near zero and satisfy the same sign condition.
\end{lemma}
\begin{proof}
We compare Fourier multipliers in the variable~$t=\log x$. Write
\begin{equation*}
 P(t)=x^{-1/2}p(x)=(\partial_t+3/2)F(t),\qquad
 N(t)=x^{-1/2}n(x)=(\partial_t+3/2)G(t)\,.
\end{equation*}
Skew-adjointness eliminates the same-side terms in~\eqref{I}. Two integrations by parts in the remaining cross term give
\begin{equation}\label{Iform}
 \begin{aligned}
 \pi I(v)&=4\iint_{(0,\infty)^2}\frac{p'(x)n'(y)}{x+y}\,dx\,dy\\
 &=8\iint_{(0,\infty)^2}\frac{p(x)n(y)}{(x+y)^3}\,dx\,dy
 =8\langle P,k_0*N\rangle\,,
 \end{aligned}
\end{equation}
where $k_0(z)=(2\cosh(z/2))^{-3}$. The boundary terms vanish by~$p(x),n(x)=O(x)$ at zero. The identity can also be obtained by regularizing the denominator with a positive additive constant.

\emph{The moment in logarithmic coordinates.}
We claim that
\begin{equation}\label{Jform}
 \pi J(v)=\cD(F)+\cD(G)+4\langle F,k_3*G\rangle\,,
\end{equation}
where~$k_3(z)=\tfrac14(\operatorname{sech}(z/2)+\operatorname{sech}^3(z/2))$. First suppose~$v$ vanishes near zero. Then the linear subtraction integrates to zero. To move the derivatives from the densities to the kernels, invert the coordinates. Set~$X=1/x$, $\sigma(X)=v(1/X)/X^2$ and
\begin{equation*}
 A(r)=\int_0^{1/r}p(x)\,dx,\qquad D(r)=\int_0^{1/r}n(x)\,dx,
 \qquad \rho=-A',\quad \ell=-D',\quad r>0\,.
\end{equation*}
Thus $\sigma(r)=\rho(r)$ and $\sigma(-r)=-\ell(r)$. The transformed kernels are
\begin{equation*}
 \pi h(1/X)=\pv\int_\R\sigma(Y)\frac{XY}{Y-X}\,dY,\qquad
 \pi V(1/X)=\int_\R\sigma(Y)(\log|X-Y|-\log|X|)\,dY\,.
\end{equation*}
For fixed~$X\ne0$, inversion sends the symmetric exclusion of radius~$\varepsilon$ about~$1/X$ to an interval about~$X$ with one-sided lengths~$X^2\varepsilon+O_X(\varepsilon^2)$. Their ratio tends to one, so the principal value is unchanged. After integration by parts in the velocity term of~\eqref{J}, the kernel against~$\sigma(X)\sigma(Y)$ before symmetrization is
\begin{equation*}
 2\sg(X)X^2\frac{XY}{Y-X}
 -2|X|^3(\log|X-Y|-\log|X|)\,.
\end{equation*}
Averaging over the two orders of~$X,Y$ and separating equal and opposite signs yields
\begin{equation}\label{density}
 \pi J=-2\iint_{(0,\infty)^2}
 \big[(\rho(r)\rho(s)+\ell(r)\ell(s))A_3(r,s)
     +2\rho(r)\ell(s)C_3(r,s)\big]\,dr\,ds\,,
\end{equation}
with~$j(r)=r^3\log r$ and
\begin{align*}
 A_3(r,s)&=\tfrac12rs(r+s)+\tfrac12(r^3+s^3)\log|r-s|
                  -\tfrac12(j(r)+j(s))\,,\\
 C_3(r,s)&=\frac{rs(r^2+s^2)}{2(r+s)}-\tfrac12(r^3+s^3)\log(r+s)
                  +\tfrac12(j(r)+j(s))\,.
\end{align*}
The term~$-\log|X|$ in the velocity makes both kernels vanish on the coordinate axes even if the half-line masses differ. Its contribution has zero mixed derivative. Differentiating in the sense of distributions gives
\begin{equation*}
 \partial_{rs}A_3=\frac{rs(r+s)}2\operatorname{fp}\frac1{(r-s)^2},
 \qquad
 \partial_{rs}C_3=-\frac{rs(r^2+6rs+s^2)}{2(r+s)^3}\,.
\end{equation*}
Here $\operatorname{fp}(1/z^2)=-(\pv(1/z))'$. Indeed, the coefficient of the logarithmic second derivative differs from~$rs(r+s)/2$ by~$(r+s)(r-s)^2/2$, and first-order principal values have coefficients vanishing on the diagonal. There is no delta term.

\emph{The diagonal finite part.}
Pairing~$\partial_{rs}A_3$ with~$A(r)A(s)$ gives
\begin{align*}
 &\lim_{\eta\downarrow0}\left[
 \iint_{|r-s|>\eta}\frac{rs(r+s)A(r)A(s)}{2(r-s)^2}\,dr\,ds
 -\frac2\eta\int_0^\infty r^3A(r)^2\,dr\right]
 =-\tfrac12\cD(F)\,.
\end{align*}
Indeed, set~$B(r)=r^{3/2}A(r)=F(-\log r)$. The transformed measure against~$B(r)B(s)$ is~$L(\log(r/s))\,dr\,ds/(rs)$. Expand~$2B(r)B(s)=B(r)^2+B(s)^2-(B(r)-B(s))^2$. For~$z=\eta/r$, the substitution~$y=s/r$ gives
\begin{equation*}
 \int_{|r-s|>\eta} L(\log(r/s))\frac{ds}{s}=
 \begin{cases}
 (\sqrt{1-z}+\sqrt{1+z})/z,&0<z<1\,,\\
 \sqrt{1+z}/z,&z\ge1 .
 \end{cases}
\end{equation*}
The two cases follow by integrating~$(1+y)/(2\sqrt y(1-y)^2)$ with primitive~$\sqrt y/(1-y)$. Subtracting~$2/z$ leaves an error in the quadratic form bounded by $C\eta\int_\eta^\infty rA(r)^2\,dr+C\eta^{-1/2}\int_0^\eta r^{5/2}A(r)^2\,dr$, tending to zero.

To justify integration by parts at the corner, first multiply both tails by a smooth cutoff vanishing on~$[0,\delta]$ and equal to one on~$[2\delta,\infty)$. On the density side its derivative terms have bounded~$L^1$ mass supported at~$r\asymp\delta$. Their interactions with the original densities tend to zero by the zero axis traces, since the original densities are supported away from zero. Their mutual interactions are $O(\delta^3(1+|\log\delta|))$ by rescaling and local logarithmic integrability. The truncated versions of~$r^{3/2}A(r)$ and~$r^{3/2}D(r)$ converge to the original weighted tails in~$H^1(d\log r)$, which suffices for convergence of~$\cD$ by the translation estimate $\|F(\cdot+v)-F\|_2\le\min(|v|\|F'\|_2,2\|F\|_2)$.

For the second diagonal term the same calculation with~$D$ gives~$-\cD(G)/2$. In logarithmic variables the mixed derivative of~$C_3$ gives~$-k_3$ after extracting the weights~$r^{3/2},s^{3/2}$. Substitution in~\eqref{density} gives~\eqref{Jform} when~$v$ vanishes near zero.

For a general~$v$, set $v_\delta(x)=\theta(|x|/\delta)v(x)$ with a smooth cutoff~$\theta=0$ on~$[0,1]$ and~$\theta=1$ on~$[2,\infty)$. These functions converge to~$v$ in~$C^\nu$ for~$0<\nu<1$ and remain uniformly Lipschitz. Their Hilbert transforms converge uniformly and stay uniformly~$C^\nu$ on a fixed compact interval containing the supports. The subtracted integrand in~\eqref{J} is bounded by~$C|x|^{\nu-1}$ near zero. Hence it converges in the integral by domination. Also~$P_\delta\to P$ and~$N_\delta\to N$ in~$L^2(dt)$. The formula $F(t)=\int_{-\infty}^t e^{-3(t-u)/2}P(u)\,du$
and its analogue for~$G$ give convergence in~$H^1$. This proves~\eqref{Jform} in full generality.

\emph{Comparison of the multipliers.}
Use~$\widehat f(\xi)=\int_\R e^{-i\xi t}f(t)\,dt$ and Fourier measure~$d\xi/(2\pi)$. The beta integral for powers of the hyperbolic secant gives
\begin{equation*}
 \widehat k_0=\frac{\pi(1+4\xi^2)}8\operatorname{sech}(\pi\xi),
 \qquad
 \widehat k_3=\frac{\pi(3+4\xi^2)}4\operatorname{sech}(\pi\xi)\,.
\end{equation*}
For example, substitute~$y=e^t$ in the transform of $(2\cosh(t/2))^{-a}$ to obtain $|\Gamma(a/2+i\xi)|^2/\Gamma(a)$. The multiplier of~$\cD$ is $2\pi\xi\tanh(\pi\xi)$. This follows by integrating $2(1-\cos(\xi v))L(v)$, using $L=-\tfrac12(\operatorname{csch}(v/2))'$ and $\int_\R\sin(\xi v)\operatorname{csch}(v/2)\,dv=2\pi\tanh(\pi\xi)$.
The last integral follows by expanding $\operatorname{csch}(v/2)$ for~$v>0$ and applying the logarithmic derivative of the product for~$\cosh(\pi\xi)$.

The mixed multiplier of~$\pi(I-cJ)$ against $\operatorname{Re}(\overline{\widehat F}\widehat G)$ is
\begin{equation*}
 \pi\big(4\xi^4+(10-4c)\xi^2+9/4-3c\big)\operatorname{sech}(\pi\xi)\,.
\end{equation*}
Omitting the constant term~$9/4-3c<0$ gives an upper bound for the integral, since the inverse transform of $\operatorname{sech}(\pi\xi)$ is positive and~$F,G\ge0$. The resulting multiplier lies between zero and~$2\kappa$ times the multiplier of~$\cD$, where $\kappa=(10-4c)/(4\pi)$. Indeed
\begin{equation*}
 4\xi^4+(10-4c)\xi^2\le4\kappa\,\xi\sinh(\pi\xi)
\end{equation*}
since~$4\kappa\pi=10-4c$ and~$4\kappa\pi^3/6>4$. Cauchy--Schwarz and Young's inequality bound this interaction by $c\cD(G)+(\kappa^2/c)\cD(F)$. Since $\kappa^2/c<0.24=c-\alpha$, this proves~\eqref{reserve}.

The extension to Lipschitz profiles follows by sign-preserving smoothing away from zero, keeping a fixed neighborhood of zero unchanged. Convergence in~$H^1$ gives convergence in~$I$, and smooth convergence of the remote Hilbert contributions near zero gives convergence in~$J$. The logarithmic primitives converge in~$H^1$ by the same one-sided convolution as above.
\end{proof}

\begin{remark}
The identities~\eqref{Iform} and~\eqref{Jform} hold for every real~$v\in C_c^\infty(\R)$ vanishing at zero. The sign condition first enters the proof of~\eqref{reserve} when we discard the negative constant term in the mixed multiplier.
\end{remark}

\section{The reflected kernel}\label{sec:image}

Odd reflection adds a kernel singular at the corner~$x=y=0$. We show that the negative term in~\eqref{reserve} controls the contribution from~$x,y>b$. The only positive error left in the estimate couples points on opposite sides of~$b$.

Consider a compactly supported real Lipschitz function~$v$ on~$[0,\infty)$ with~$v(0)=v(b)=0$ and~$(x-b)v(x)\ge0$, where~$b>0$. Assume~$v$ is smooth near~$b$. Write~$v_*(r)=v(b+r)$, extending by zero for~$r<-b$. For~$x,y>0$ put
\begin{equation}\label{mirrorK}
 K_b(x,y)=\frac1{|x-b|}\int_0^1
           \frac{\theta\,d\theta}{(b+y+\theta(x-b))^2}\,.
\end{equation}
This kernel is locally integrable against~$|v(x)v(y)|$ even at the corner. Indeed, bounding the numerator~$\theta$ by one gives
\begin{equation*}
 K_b(x,y)\le\frac{1}{|x-b|(b+y)(x+y)}\,,
\end{equation*}
and~$v$ vanishes linearly or faster at~$0$ and~$b$. Define
\begin{equation*}
 \mathcal X_b(v)=
 \iint_{\{(x-b)(y-b)<0\}}|v(x)v(y)|K_b(x,y)\,dx\,dy\,.
\end{equation*}
Both integration variables range over the positive half-line unless otherwise indicated.

\begin{lemma}\label{image}
For~$c=99/100$ one has
\begin{align}
 &\pi(I(v_*)-cJ(v_*))
 +4\left(\iint_{x,y>b}-\iint_{x,y<b}\right)
       \frac{v(x)v(y)}{(x+y)^3}\,dx\,dy \notag\\
 &\hspace{20mm} -2c\iint v(x)v(y)K_b(x,y)\,dx\,dy
 \le 2c\,\mathcal X_b(v).
 \label{imageineq}
\end{align}
\end{lemma}

\begin{proof}
Both terms on the square~$0<x,y<b$ are nonpositive. The interaction across~$b$ from~$K_b$ gives exactly the right-hand side. It suffices to bound the remaining integral over~$x,y>b$ by~$\alpha\cD(F)$ in~\eqref{reserve}, where
\begin{equation*}
 U(r)=\int_0^r v(b+z)\,dz,\qquad F(\log r)=r^{-3/2}U(r),\qquad r>0\,.
\end{equation*}
Write~$B=2b$,~$x=b+r$,~$y=b+s$,~$h=B+r+s$. Elementary differentiation gives
\begin{align*}
 K_b(b+r,b+s)&=\frac{\log(1+r/(B+s))-r/h}{r^3}\,,\\
 \partial_s K_b(b+r,b+s)&=-\frac{1}{r(B+s)h^2}\,,\\
 D_B(r,s)&=\partial_r\partial_s K_b(b+r,b+s)
       =\frac{h+2r}{r^2(B+s)h^3}\,.
\end{align*}
Integrating by parts in both variables and symmetrizing gives the kernel $48/h^5-c(D_B(r,s)+D_B(s,r))$ against~$U(r)U(s)\,dr\,ds$. Here~$U(r)=O(r^2)$ at zero and is constant at infinity. For the nonsymmetric kernel, integrate first in~$r$ and then in~$s$. Use $-\partial_rK_b\ge0$ and $\partial_s\partial_r K_b\ge0$ to pass to the limit by monotone convergence. The boundary products vanish for each fixed positive value of the other variable.

As~$U\ge0$, decreasing~$c$ to~$\alpha=3/4$ in this last kernel gives an upper bound. With measure~$dr/r\,ds/s$ against $F(\log r)F(\log s)$, the new symmetric kernel is
\begin{equation*}
 M_B(r,s)=(rs)^{5/2}
 \left(\frac{48}{h^5}-\alpha(D_B(r,s)+D_B(s,r))\right)\,.
\end{equation*}
We prove
\begin{equation}\label{row}
 \int_0^\infty M_B(r,s)\frac{ds}{s}\le0,\qquad
 M_B(r,s)\ge-2\alpha L(\log(r/s))\,.
\end{equation}
For the second bound,~$D_B\le D_0$ and
\begin{equation*}
 (rs)^{5/2}(D_0(r,s)+D_0(s,r))=2 k_3(\log(r/s))\,.
\end{equation*}
Here $k_3(z)/L(z)=1-\operatorname{sech}^4(z/2)\le1$. Homogeneity and the bounds at~$B=0$ also give uniform absolute row integrability.

For the first bound put $t=r/(B+r)\in(0,1]$,~$y=s/(B+r)$. Removing the positive factor~$t^{5/2}$, the first term has row integral
\begin{equation*}
 48\int_0^\infty\frac{y^{3/2}}{(1+y)^5}\,dy=\frac{9\pi}{8}\,.
\end{equation*}
For the sum of the two~$D_B$ terms, the same normalization gives
\begin{align*}
 &\int_0^\infty\frac{y^{3/2}}{(1+y)^3}
 \left(\frac{1+2t+y}{t^2(1-t+y)}+\frac{1+3y}{y^2}\right)dy\\
 &\hspace{12mm}=\frac{3\pi}{4}+\frac{3\pi}{8t^2}
   +\frac3t\int_0^\infty\frac{y^{3/2}}{(1+y)^3(1-t+y)}\,dy\,.
\end{align*}
The evaluations use~$\int_0^\infty y^{a-1}(1+y)^{-m}\,dy=\Gamma(a)\Gamma(m-a)/\Gamma(m)$ for~$0<a<m$. In the last integral, use~$(y+1-t)^{-1}\ge y^{-1}-(1-t)y^{-2}$ to bound it below by~$\pi/8-(1-t)3\pi/8$. The normalized sum is therefore at least
\begin{equation*}
 \frac{3\pi}{8}\left(4+\left(\frac1t-1\right)^2\right)\ge\frac{3\pi}{2}\,.
\end{equation*}
Multiplication by~$\alpha=3/4$ gives at least~$9\pi/8$, proving the row bound. The identity~$2ab=a^2+b^2-(a-b)^2$ and the two bounds in~\eqref{row} now yield
\begin{equation*}
 \iint M_B(r,s) F(\log r)F(\log s)\frac{dr}{r}\frac{ds}{s}
 \le\alpha\cD(F)\,.
\end{equation*}
Combining this estimate with~\eqref{reserve} proves~\eqref{imageineq}.
\end{proof}

\section{Fisher information on a half-period}\label{sec:fisher}

At a simple zero~$z$ the Fisher density has a logarithmically divergent integral. Its leading coefficient is the conserved slope magnitude, so we can subtract the divergence before differentiating in time. We also subtract a localized moment at~$b$ to use the comparison in Lemma~\ref{image}.

Fix~$a\in(0,1/16)$ and a smooth even function~$\chi$ with values in~$[0,1]$, equal to one on~$[-a,a]$ and supported in~$(-2a,2a)$. Write~$s_z=|w'(z)|$ for~$z=0,b,\pi$ and~$\epsilon(x)=\sg(x-b)$. Let~$e_w=w'^2/|w|$ where~$w\ne0$ and set~$e_w=0$ on the zero set. Define
\begin{equation*}
 \mathcal F=\operatorname{fp}\int_0^\pi e_w\,dx,\qquad
 \mathcal M=\operatorname{fp}\int_0^\pi
           \frac{\chi(x-b)|w(x)|}{(x-b)^2}\,dx\,.
\end{equation*}
For~$\mathcal F$, delete intervals of radius~$\eta$ about~$0,b,\pi$ and add~$(s_0+2s_b+s_\pi)\log\eta$ before taking~$\eta\downarrow0$. For~$\mathcal M$, delete only the interval about~$b$ and add~$2s_b\log\eta$. The estimates below justify both limits. Put
\begin{equation}\label{Y}
 D=C_0(1+\|w\|_{H^3}^2)^{1/2},\qquad
 Y=\mathcal F-c\mathcal M+A\log D,\qquad c=99/100\,.
\end{equation}
Choose~$C_0$ large enough that~$D\ge e^2+\|w\|_{C^2}$, increasing it below if necessary. We then choose~$A$. All estimates are uniform in~$b$ and~$t$.

\begin{lemma}\label{coerc}
Let~$h=D^{-4}$ and~$S=1+\int_{\{x\in(0,\pi):\,\operatorname{dist}(x,\{0,b,\pi\})\ge h\}}e_w(x)\,dx$. For sufficiently large~$C_0$ and~$A$ we have
\begin{align}
 &Y\ge 1+\log D+(1-c)S,\qquad
 \int_0^\pi |w'|+\|w\|_\infty\le C\sqrt Y\,,\label{coerc1}\\
 &\|w'\|_2+\|q\|_\infty\le C Y^{3/4},\qquad
 |w(x)|\le CY|x-z|\quad(0\le x\le\pi,\ z=0,b,\pi)\,,\label{coerc2}\\
 &|(\log D)'|\le C Y^{3/4}\,.\label{coerc3}
\end{align}
\end{lemma}

\begin{proof}
A simple endpoint of slope magnitude~$s_z>0$ is separated from every other zero by at least~$s_z/D$, by Taylor's formula. Choose~$C_0$ large enough that such distances exceed~$10h$. Within~$h$ of this endpoint the Taylor estimates give $e_w=s_z/|x-z|+O(D)$,~$|w(x)|\le C|x-z|$ and~$|w'(x)|\le C$.

At an endpoint of zero slope one has~$e_w\le C D$ on the same neighborhood. Indeed~$|w'|\le Dh$ there, and on each adjacent sign arc we extend~$p=|w|$ by zero across every endpoint of that arc at which the slope vanishes. Across these endpoints the extended derivative is Lipschitz with constant at most~$D$. The segment of length~$|p'|/D\le h$ in the decreasing direction cannot meet a simple endpoint. Taylor's bound for the nonnegative extension at displacement~$-p'/D$ gives~$|p'|^2\le2Dp$. On a compact subinterval of a sign arc, apply the same argument to a nonnegative smooth localization of~$p$, replacing~$D$ by a bound for its second derivative. This proves local integrability across arbitrary interior zero sets. Overlap of neighborhoods of two zero-slope endpoints causes no loss. Thus
\begin{equation*}
 \mathcal F\ge S-C(1+\log D)\,.
\end{equation*}

To estimate~$\mathcal M$ use~$p(r)=|w(b\pm r)|$ on each side, up to the corresponding axis. The finite part for~$r<h$ is bounded above by a constant, by the Taylor bounds at~$b$. On a side of length~$\ell$, use the identity
\begin{equation}\label{Hardy}
 \frac{p'^2}{p}-\frac p{r^2}
 =\frac{(p'-p/r)^2}{p}+2(p/r)'\,.
\end{equation}
At zeros the quotients are set to zero, so the identity holds almost everywhere. If~$\ell>2h$, integrate over~$(h,\ell-h)$. The upper boundary term has the favorable sign, and~$p(h)/h\le C$. The remaining part with~$r\ge h$ within~$h$ of the axis contributes at most~$C$, since~$p(r)\le C(\ell-r)$ there. This also covers~$h<\ell\le2h$. If~$\ell\le h$, both endpoint slopes vanish and~$p(r)\le Dr^2/2$. Since~$\chi\le1$, we obtain~$\mathcal M\le S+C$. Taking~$A$ large proves the first inequality in~\eqref{coerc1}.

Outside the deleted intervals, Cauchy--Schwarz and Proposition~\ref{mass} give $\int|w'|\le C\sqrt S$. On the intervals themselves~$|w'|\le C$. Since~$w(0)=0$, this proves the rest of~\eqref{coerc1}. Likewise $\int |w'|^2\le C+\|w\|_\infty S$. The~$H^1$ bound for the Hilbert transform and Sobolev embedding give the first estimate in~\eqref{coerc2}. To prove the pointwise bound, let~$V$ be the maximum of~$|w|$ between~$z$ and~$x$. Integrating~$|w'|$ up to a maximizing point, distinguishing the deleted intervals from the rest, gives $V\le C|x-z|+\sqrt{V |x-z|S}$.

Finally, with $D_t=\partial_t+u\partial_x$,
\begin{equation*}
 D_t w'''=w q'''+2w'q''-2qw'''\,.
\end{equation*}
The identity follows by differentiating~$D_t w'=wq'$. The transport term in the~$L^2$ energy is bounded by $C\|q\|_\infty\|w'''\|_2^2$. For the product use
\begin{equation*}
 \|w'q''\|_2\le\|w'\|_6\|q''\|_3
 \le C\|w\|_\infty\|w'''\|_2
\end{equation*}
by the periodic Gagliardo--Nirenberg inequalities and Hilbert transform boundedness on~$L^3$. The same energy bound holds for the lower derivatives by~$D_t w=qw$,~$D_t w'=wq'$ and $D_t w''=wq''+w'q'-qw''$, using $\|w'\|_4^2\le C\|w\|_\infty\|w''\|_2$. Using~$\|w\|_{H^3}^2=\sum_{j=0}^3\|\partial_x^j w\|_2^2$ in~\eqref{Y}, we obtain~$|(\log D)'|\le C(\|w\|_\infty+\|q\|_\infty)$, which proves~\eqref{coerc3}.
\end{proof}

The interaction~$\mathcal X_b$ in Lemma~\ref{image} is asymmetric in~$x,y$. When~$x<b<y$ the small mass on~$(0,b)$ compensates for the singular weight. In the reverse order we use the decay of the kernel for large~$x-b$.

\begin{lemma}\label{X}
For~$b\le\pi/2$, set $v(x)=\chi(x-b)w(x)$ on~$0<x<\pi$, extended by zero to the rest of the positive half-line. Then
\begin{equation}\label{Xbound}
 \mathcal X_b(v)\le CY\sqrt{\log(e+Y)}\,.
\end{equation}
\end{lemma}
\begin{proof}
Write~$m=\int_0^b |w|$. Proposition~\ref{mass} implies $m\le C b^2\log(e/b)$ throughout this range, by increasing the constant. When~$x<b<y$ the denominator~$b+y+\theta(x-b)$ in~\eqref{mirrorK} is at least~$y\ge (b+y)/2$. Therefore this part of~$\mathcal X_b$ is at most
\begin{equation*}
 C\left(\int_0^b\frac{|v(x)|}{b-x}\,dx\right)
 \left(\int_b^\infty\frac{|v(y)|}{(b+y)^2}\,dy\right)\,.
\end{equation*}
The first factor is at most~$C\sqrt{Ym}$ by splitting at distance~$\sqrt{m/Y}$ from~$b$ and using~\eqref{coerc2}. If~$m=0$ the interaction vanishes. Put~$z=b\sqrt Y$. For~$z\ge1$ the second factor is at most~$C/b^2$ by the mass bound. Their product is then bounded by~$CY\sqrt{\log(e/b)}/z$, and~$b\ge Y^{-1/2}$.

For~$z<1$, split the second integral at~$Y^{-1/2}$. On the lower range~$|v(y)|\le CY y$, and on the upper range use total mass. This gives~$CY(1+|\log z|)$ for that factor. The product is bounded by
\begin{equation*}
 C Y z(1+|\log z|)\sqrt{\log(e\sqrt Y/z)}
 \le C Y\sqrt{\log(e+Y)}\,.
\end{equation*}

When~$y<b<x$, put~$r=x-b$. The exact kernel~\eqref{mirrorK} satisfies
\begin{equation*}
 K_b(x,y)\le
 \begin{cases}
  C/(r b^2),& 0<r\le b\,,\\
  r^{-3}\log(1+r/b),& r>b .
 \end{cases}
\end{equation*}
Using~$|v(b+r)|\le CYr$ and~$\int_b^\infty r^{-2}\log(1+r/b)\,dr\le C/b$ gives the bound~$CYm/b\le CY$.
\end{proof}

\section{Evolution of the half-period energy}\label{sec:close}

We compute the derivatives of the two finite parts in~\eqref{Y}. At any given time we may assume~$b\le\pi/2$. Indeed, translation by~$\pi$ replaces~$w(x)$ on the half-period by~$-w(\pi-x)$ and~$b$ by~$\pi-b$. This fixed translation preserves~$\mathcal F$,~$\mathcal M$ and~$D$ as functions of time, hence also their derivatives.

Use~$v$ from Lemma~\ref{X} and~$v_*(r)=v(b+r)$ on the real line with zero extension. Recall~$I,J$ from~\eqref{I}--\eqref{J}. The two derivative estimates needed below are
\begin{align}
 \mathcal F'&\le 2s_b q(b)+I(v_*)
   +\frac4\pi\left(\iint_{x,y>b}-\iint_{x,y<b}\right)
       \frac{v(x)v(y)}{(x+y)^3}\,dx\,dy + CY,
       \label{Fprime}\\
 \mathcal M'&=2s_b q(b)+J(v_*)
       +\frac2\pi\iint v(x)v(y)K_b(x,y)\,dx\,dy+O(Y).
       \label{Mprime}
\end{align}
All double integrals in these two formulas are over positive half-line variables with the indicated restrictions.

\subsection{Flux at the zeros}
Away from the zeros, the identity~$(\partial_t+u\partial_x)w'=wq'$ gives
\begin{equation*}
 \partial_t e_w+\partial_x(u e_w)=2\epsilon(x) w'(x)H w'(x)\,.
\end{equation*}
This balance law extends across the interior contact set in the weak sense. In fact, at labels where~$w=w'=0$ the transported density~$e_w(t,X)X_\alpha$ and its derivative are both zero. At all other interior labels the derivative is $2\epsilon w' q' X_\alpha$, bounded on compact regular time intervals. The initial density is locally integrable by Lemma~\ref{coerc}. This justifies the transport calculation also for infinitely many contacts.

Excluding intervals of radius~$\eta$ at the three endpoints gives in the limit
\begin{equation}\label{flux}
 \mathcal F'=s_0 q(0)+2s_b q(b)+s_\pi q(\pi)
    +2\int_0^\pi\epsilon(x) w'(x) H w'(x)\,dx\,.
\end{equation}
Each retained side of an endpoint~$z$ supplies~$s_z q(z)$, since $u(z+r)-u(z)=q(z)r+O(r^2)$ and $|r|e_w(z+r)\to s_z$. More precisely, one can insert a smooth cutoff increasing from zero to one for~$\eta<|r|<2\eta$. Its material derivative gives the indicated limit at a simple zero. At a zero-slope endpoint the flux is~$O(\eta D)$ on compact regular time intervals by the local bound on~$e_w$, even for accumulating contacts. The smooth cutoff changes the finite part by a constant multiple of the conserved slopes. The logarithmic counterterms are constant, and~$b$ stays away from the axes on each such time interval. By~\eqref{coerc2}, the fluxes at~$0$ and~$\pi$ are~$O(Y^{3/4})$.

Put $k(x)=(2\pi)^{-1}\cot(x/2)$. Evenness of~$w'$ and symmetrization express the last integral in~\eqref{flux}, including its factor two, as the sum of the kernels
\begin{equation*}
 (\epsilon(x)-\epsilon(y))k(x-y),\qquad
 (\epsilon(x)+\epsilon(y))k(x+y)
\end{equation*}
against~$w'(x)w'(y)$ on~$(0,\pi)^2$. For the first kernel replace~$k(x-y)$ by~$1/(\pi(x-y))$ and the two derivatives by~$v'$ to get~$I(v_*)$. The error is~$O(Y)$. Indeed~$k(d)-1/(\pi d)$ is bounded on~$[-\pi,\pi]$, and where the signs differ and a cutoff differs from one or has nonzero derivative,~$|x-y|\ge a$. We use $\|w'\|_1+\|v'\|_1\le C\sqrt Y$ throughout.

For the second kernel write
\begin{equation*}
 k(x+y)=\frac1{\pi(x+y)}
       -\frac1{\pi(2\pi-x-y)}+O(1)\,.
\end{equation*}
The pole at~$x+y=2\pi$ gives a nonpositive term up to~$O(Y)$. To see this replace $\epsilon(x)+\epsilon(y)$ by~$2$ at this pole. The difference is supported where at least one argument is~$\le\pi/2$. The resulting quadratic form has a minus sign and a positive semidefinite kernel, by $(2\pi-x-y)^{-1}=\int_0^\infty e^{-t(\pi-x)}e^{-t(\pi-y)}dt$.

At the pole~$x+y=0$ the mixed terms vanish because the two signs cancel. On~$0<x,y<b$ two integrations by parts give the contribution
\begin{equation*}
 -\frac4\pi\iint_{x,y<b}\frac{w(x)w(y)}{(x+y)^3}\,dx\,dy\le0\,.
\end{equation*}
Here~$w(0)=w(b)=0$. At the corner, first replace~$x+y$ by~$x+y+\eta$ and then pass to the limit using linear vanishing. Replacing~$w$ by~$v$ in this last integral gives an upper bound since~$w$ has one sign on the arc and~$0\le\chi\le1$. On~$x,y>b$, if either derivative changes when we replace~$w'$ by~$v'$, then~$\max(x,y)\ge b+a$. Thus~$x+y\ge a$, and the error is~$O(Y)$ by the variation bound. Integrating twice by parts on this square gives the positive term in~\eqref{Fprime}.

\subsection{The localized moment}
Write~$r=x-b$,~$E_b=(-b,\pi-b)$ and~$U(r)=u(b+r)-u(b)$. Since~$|w(b+r)|=\sg(r)w(b+r)$ on~$E_b$, differentiation at fixed~$r$ gives
\begin{equation}\label{diffm}
 \mathcal M'=\int_{E_b}\frac{\sg r}{r^2}
 \left(q(b+r)v_*-U(r)v_*'+U(r)\chi'(r) w(b+r)\right)\,dr\,.
\end{equation}
The moving ends of~$E_b$ give no boundary terms since~$w$ vanishes at both axes. Near zero the expression in parentheses is~$O(r^2)$ by conservation of~$w'(b)$. This argument and the cutoff calculation for~\eqref{flux} give local absolute continuity of both finite parts.

For~$h\in L^2(E_b)$ smooth near zero with primitive~$V(r)=\int_0^r h(s)\,ds$, write
\begin{equation*}
 \mathcal J[h]=\int_{E_b}\frac{\sg r}{r^2}
 \left((h(r)-h(0))v_*-(V(r)-rh(0))v_*'\right)\,dr\,.
\end{equation*}
The identity $\int_{E_b}\sg(r)(v_*-r v_*')/r^2\,dr=2s_b$ follows by integrating the derivative of~$v_*(r)/r$ separately on both sides. Thus the first two terms of~\eqref{diffm} give $2s_b q(b)+\mathcal J[q(b+\cdot)]$.

Throughout~$E_b$ decompose
\begin{equation}\label{decomp}
 q(b+r)=H_{\R}v_*(r)+ h_m(r)+R(r),\qquad
 h_m(r)=-\frac1\pi\int_0^\infty \frac{v(y)}{b+r+y}\,dy\,.
\end{equation}
The first term contributes~$J(v_*)$ since~$v_*$ vanishes off~$E_b$. For the reflected term write~$V_m(r)=\int_0^r h_m(s)\,ds$. Integration by parts gives
\begin{align*}
 \mathcal J[h_m]
 &=2\int_{E_b} \frac{\sg r}{r^2}v_*(r)
       \left(h_m(r)-\frac{V_m(r)}r\right)dr\\
 &=\frac2\pi\iint v(x)v(y)K_b(x,y)\,dx\,dy\,.
\end{align*}
Indeed, the difference in parentheses is $r\int_0^1\theta h_m'(\theta r)\,d\theta$. The subtracted linear part removes the boundary at~$r=0$, and~$v_*(-b)=0$. All these integrals are absolutely convergent for fixed~$b>0$, by the endpoint zeros and~\eqref{mirrorK}.

It remains to bound the contribution of~$R$ in~\eqref{decomp}. When~$|r|<a/2$ with~$x=b+r\ge0$, the direct and reflected singularities have both been removed. In the formula $q(x)=\pv\int_0^\pi w(y)(k(x-y)-k(x+y))\,dy$,
the kernel remainders after subtracting the line poles are smooth with bounded first derivative on this range, since~$x\le\pi/2+a/2$. Where~$1-\chi(y-b)\ne0$, one has~$|x-y|\ge a/2$ and~$x+y\ge |x-y|$. Proposition~\ref{mass} gives
\begin{equation*}
 |R(0)|\le C,\quad |R(r)-R(0)|\le C|r|,\quad
 \left|\int_0^r(R(s)-R(0))\,ds\right|\le Cr^2\,.
\end{equation*}
Thus the near part of~$\mathcal J[R]$ is at most $C\int_{E_b}(|v_*|/|r|+|v_*'|)\,dr\le CY$ by Lemma~\ref{coerc}. On the remaining support the weight is bounded. Each of~$q(b+\cdot)$,~$H_\R v_*$ and~$h_m$ has~$L^2(E_b)$ norm at most~$C\|w\|_2$, by the Hilbert transform bound on the circle or on the line, using reflection for~$h_m$. Proposition~\ref{mass} and~\eqref{coerc1} give~$\|w\|_2\le CY^{1/4}$. Hence~$\|R\|_{L^2(E_b)}+\|U\|_\infty+\|\int_0^{\,\cdot}R(s)\,ds\|_\infty\le CY^{1/4}$. Pair~$R$ with~$v_*$ in~$L^2$ and its primitive with~$v_*'$ in~$L^\infty\times L^1$. Since~$\|v_*'\|_1\le C\sqrt Y$, the outer integral is~$O(Y)$. The cutoff term in~\eqref{diffm} is supported away from zero and satisfies the same bound. This proves~\eqref{Mprime}.

\subsection{Global regularity for odd data}
\begin{proof}[Proof of Theorem~\ref{main}]
Combining~\eqref{Fprime},~\eqref{Mprime} and Lemma~\ref{image} gives
\begin{equation*}
 (\mathcal F-c\mathcal M)'
 \le 2(1-c)s_b q(b)+CY+\frac{2c}{\pi}\mathcal X_b(v)\,.
\end{equation*}
Lemma~\ref{coerc} and~\eqref{Xbound} give, almost everywhere,
\begin{equation*}
 Y'\le C Y\sqrt{\log(e+Y)}\,.
\end{equation*}
Thus~$(\sqrt{\log(e+Y)})'\le C$ almost everywhere. Integrating bounds~$Y$ on~$[0,T)$. By~\eqref{coerc1},~$\log D\le Y$, so~$\|w\|_{H^3}$ stays bounded. The local theory in Section~\ref{sec:intro} gives smooth continuation past~$T$.
\end{proof}

\section{Continuation by averages at moving zeros}\label{geom:section}

We now allow arbitrary mean and impose no symmetry. The real-line comparison of Section~\ref{sec:real} still applies near each upward transition. To keep its support inside the two adjacent arcs, we let the radius of the cutoff vary with the shorter arc length. The rate of change of the shorter arc length and the local velocity increment share the same linear term. This cancellation lets us use averages only at scales comparable to or larger than that arc.

Let~$w=\omega(t,\cdot)$ be a smooth solution of~\eqref{dg} on~$[0,T)$,~$T<\infty$. Fix an initial partition into~$2N$ alternating weak sign arcs and transport it by the flow. Denote the material endpoints in cyclic order by~$z_i$, the length from~$z_i$ to~$z_{i+1}$ by~$\ell_i$, and the set of endpoints by~$Z=Z_+\cup Z_-$. The signs assigned at time zero determine~$Z_\pm$ even on zero intervals. For the circle ball~$B(z,r)$, set
\begin{equation}\label{geom:observables}
 d_{z_i}=\tfrac1{32}\min(\ell_{i-1},\ell_i),\qquad
 L=1+\max_{z\in Z}\ \sup_{d_z\le r\le\pi}
                \frac1r\int_{B(z,r)}|w(x)|\,dx\,.
\end{equation}
In particular~$d_z\le\pi/32$. The lower cutoff in each supremum is determined by the two arcs meeting at that endpoint. The quantity in~\eqref{intro:average} satisfies
\begin{equation}\label{geom:down}
                        L_-\le L\le 33L_-\,.
\end{equation}
Indeed, for~$b\in Z_+$ choose the endpoint~$a\in Z_-$ across a shorter adjacent arc. Then~$d_a\le d_b$. For~$r\ge d_b$ the ball~$B(b,r)$ lies in $B(a,\min(33r,\pi))$ up to a null set. The larger ball is admissible for~$L_-$, which proves the comparison.

\begin{theorem}[Averages at downward transitions]\label{geom:theorem}
The solution extends smoothly past~$T$ if and only if $\int_0^T L_-(t)\,dt<\infty$.
If~$T$ is a finite maximal time, there are constants~$c_1>0$,~$C_1<\infty$ such that
\begin{equation}\label{geom:necessary}
 \int_0^t L_-(s)\,ds\ge c_1\log\frac1{T-t}-C_1\qquad(0\le t<T)\,.
\end{equation}
In particular, for~$M=\int_\T |w|$ and $\Delta=\min_i\ell_i$,
\begin{equation*}
 \int_0^T\frac{M(t)}{\Delta(t)}\,dt<\infty
 \quad\Longrightarrow\quad\text{smooth continuation past }T\,.
\end{equation*}
At a finite singular time the same logarithmic lower bound, with adjusted constants, holds for $\int_0^t M(s)/\Delta(s)\,ds$.
\end{theorem}

\begin{proof}
Constants may depend on~$N$ and the initial endpoint slopes. We construct a positive energy~$Y$ satisfying~$Y'\le CLY$, with~$C$ independent of the arc lengths. The key point is to control the terms from differentiating the moving cutoffs without estimating the full strain by~$L$.

\emph{Finite parts and variation.}
Choose a fixed smooth even~$\theta$ with values in~$[0,1]$, equal to one on~$[-1,1]$ and zero outside~$(-2,2)$. Write~$s_z=|w'(z)|$, constant under the flow, and~$e_w=w'^2/|w|$ off the zeros, with value zero on the zero set. Use the energy
\begin{align}
 \mathcal F_*&=\operatorname{fp}\int_\T e_w,\qquad
 \mathcal M_b=\operatorname{fp}\int_{-\pi}^{\pi}
     \theta(r/d_b)\frac{|w(b+r)|}{r^2}\,dr\quad(b\in Z_+)\,,\notag\\
 Y&=1+M+\mathcal F_*-c\sum_{b\in Z_+}\mathcal M_b
                              +A\log D,\qquad c=99/100\,,\label{geom:energy}\\
 D&=C_0(1+\|w\|_{H^3}^2)^{1/2},\qquad h=D^{-4}\,.\notag
\end{align}
For the first finite part delete a radius~$\eta$ at every endpoint and add $2\sum_z s_z\log\eta$. For the second delete~$|r|<\eta$ and add~$2s_b\log\eta$. Take the limit as~$\eta\downarrow0$ in each expression.

With~$C_0,A$ large enough, the proof of Lemma~\ref{coerc} gives
\begin{equation}\label{geom:coercivity}
 Y\ge 1+M+\log D+(1-c)\int_{\{\operatorname{dist}(x,Z)\ge h\}}e_w(x)\,dx\,.
\end{equation}
Indeed, choose~$C_0$ so that each simple zero is more than~$64h$ from every other zero. Within distance~$h$ of a zero-slope endpoint one has~$e_w\le CD$. Each sign arc has exactly one endpoint in~$Z_+$. On that arc the subtracted integral is bounded above by the corresponding one-sided finite part with the cutoff omitted, using distance measured along the arc from its upward endpoint. This remains valid if the length exceeds~$\pi$, since the cutoff is supported in the initial~$2d_b$ portion of that side. Apply~\eqref{Hardy} on the arc after deleting~$h$ at either end, as in Lemma~\ref{coerc}. If the arc has length at most~$2h$, both endpoints have zero slope and the subtracted term is at most~$CDh$ by Taylor's formula.

Consequently $\sum_b\mathcal M_b\le C+\int_{\operatorname{dist}(x,Z)\ge h}e_w(x)\,dx$. As in Lemma~\ref{coerc}, the Fisher finite part dominates the same integral up to~$C(1+\log D)$. This proves~\eqref{geom:coercivity}.

It is useful to have a local form of the variation estimate. Define the positive measure
\begin{equation*}
 d\mu(x)=\frac{w'(x)^2}{|w(x)|+h}\,dx\,.
\end{equation*}
Its total mass is at most~$CY$ by~\eqref{geom:coercivity}, since~$|w'|\le C$ on the deleted intervals, whose total length is at most~$4Nh$. For every measurable~$J\subset\T$,
\begin{equation}\label{geom:variation}
 \int_J |w'|\le\left(\mu(J)\int_J(|w|+h)\right)^{1/2}\,.
\end{equation}
In particular $\|w'\|_1^2\le C L Y$, since~$M\le\pi L$. Using also~$M\le Y$ and a zero of~$w$, we obtain
\begin{equation}\label{geom:global}
 W=\|w\|_\infty\le CY,\quad
 \|w'\|_2^2\le (W+h)\mu(\T)\le CY^2,\qquad
 \|q\|_\infty+|(\log D)'|\le CY\,.
\end{equation}
The last estimates follow from the~$H^1$ bound for the Hilbert transform and the derivative energy calculation in Lemma~\ref{coerc}. From~$M'=2\int_\T|w|q$ we also have~$|M'|\le CLY$.

Fix~$z\in Z$ and set~$d=d_z$. For any fixed~$K\ge1$, interpreting balls of radius at least~$\pi$ as the circle, we have
\begin{align}
 |w(z+x)|&\le CY|x|\qquad(|x|\le\pi)\,,\label{geom:linear}\\
 \sup_{B(z,Kd)}|w|+\int_{B(z,Kd)}|w'|
    &\le C_K\min(Yd,\sqrt{YLd}),\qquad
 \int_{B(z,Kd)}|w|^2\le C_K LYd^2\,.\label{geom:local}
\end{align}
For~\eqref{geom:linear} integrate~$|w'|$ from~$z$ to a point maximizing~$|w|$ on the segment. The deleted intervals contribute at most~$C|x|$, and the rest contributes at most $\sqrt{CY |x|\sup |w|}$ with the supremum on that segment. This proves the claim and gives the variation bound~$C_KYd$ by the same splitting. The other variation bound follows from~\eqref{geom:variation} and $\int_{B(z,Kd)}|w|\le C_K Ld$. The bound for the integral of~$|w|^2$ follows by multiplying the latter mass bound by~$C_KYd$.

\emph{Localization of the Fisher derivative.}
Let~$\epsilon$ be the assigned sign on the sectors. At each~$z$ set $v_z(x)=\theta(x/d_z)w(z+x)$, extended by zero on the line. The transport and cutoff proof of~\eqref{flux}, performed on the full circle, yields
\begin{equation}\label{geom:fisher}
 \mathcal F_*'=2\sum_{z\in Z}s_z q(z)+I_\T,\qquad
 I_\T=2\int_\T\epsilon(x)w'(x)H w'(x)\,dx\,.
\end{equation}
We claim
\begin{equation}\label{geom:localized}
 \left|I_\T-\sum_{b\in Z_+}I(v_b)+\sum_{z\in Z_-}I(v_z)\right|
 \le CLY\,.
\end{equation}
The symmetric kernel for~$I_\T$ is $(\epsilon(x)-\epsilon(y))k(x-y)$, where $k(r)=(2\pi)^{-1}\cot(r/2)$.
On~$B(z,d_z)^2$ the corresponding signed line kernel is the same with~$k(r)$ replaced by~$1/(\pi r)$. These squares are disjoint. The error from the kernel difference is bounded by~$C\|w'\|_1^2$. In any of the extracted line forms outside its square, the kernel is nonzero only when the coordinates have opposite signs relative to~$z$, in which case their distance is at least~$d_z$. This part is bounded by $C\|v_z'\|_1^2/d_z\le CLY$, by~\eqref{geom:local} and $\|v_z'\|_1\le C\int_{B(z,2d_z)}|w'|$.

For every remaining pair with different signs, a shortest connecting arc contains at least one endpoint~$z$. Bound the contributions by summing over such endpoints. Distances from the pair to~$z$ sum to the distance between the pair. Use the ball of radius~$d_z$ as block~$0$ and successive annuli of outer radii~$r_j=2^j d_z$ as blocks~$j\ge1$, stopping when the radius reaches or exceeds~$\pi$. Write~$r_0=d_z$,~$\mu_j$ for the mass of the block under~$\mu$. At least one block index is positive. For indices~$j,k$ the kernel has magnitude at most~$C/\max(r_j,r_k)$. By~\eqref{geom:variation} the contribution is bounded by
\begin{equation*}
 CL\,2^{-|j-k|/2}\sqrt{\mu_j\mu_k}\,.
\end{equation*}
Since~$\sum_{\ell\in\mathbb Z}2^{-|\ell|/2}<\infty$, summing with~$2\sqrt{\mu_j\mu_k}\le\mu_j+\mu_k$ gives at most~$CL\mu(\T)$ for each endpoint. This proves~\eqref{geom:localized}. At a downward transition~$z$, the profile~$-v_z$ satisfies the sign condition of Lemma~\ref{comparison}. By~\eqref{Iform}, $I(v_z)=I(-v_z)\ge0$. We can therefore discard~$-I(v_z)$ in an upper bound for~$I_\T$. The endpoint fluxes in~\eqref{geom:fisher} still have to be estimated.

\emph{The common linear term.}
For~$b\in Z_+$ put~$d=d_b$,~$v=v_b$ and~$U(x)=u(b+x)-u(b)$. Define
\begin{equation*}
 g=H_\R v,\qquad V(x)=\int_0^x g(s)\,ds,\qquad R(x)=q(b+x)-g(x)\,.
\end{equation*}
Write~$R_*=R(0)$ and~$p=(dY/L)^{1/2}$. We will compare both the velocity increment~$U(x)$ and the rate of change of the cutoff radius with the linear field~$xR_*$. We first prove
\begin{align}
 |R(x)-R_*|&\le CL |x|/d\quad (|x|\le d/2)\,,\label{geom:small}\\
 \int_{|x|\le2d}|R(x)-R_*|\,|v(x)|\,dx&\le CLYd^2\,,\label{geom:product}\\
 \sup_{|x|\le32d}|U(x)-xR_*|+
 \sup_{|x|\le2d}|V(x)|&\le CLd(1+\log(1+p))\,.\label{geom:increment}
\end{align}

Split the vorticity around~$b$ at distance~$128d$ into near and far parts, with the far part empty if~$128d\ge\pi$. The far strain~$q_f$ obeys
\begin{equation*}
 \sup_{|x|\le32d}|q_f'(b+x)|\le CL/d\,.
\end{equation*}
Indeed, the differentiated kernel at distance~$r$ from~$b$ has bound~$C/r^2$ on this range, and the mass on the corresponding dyadic annulus is at most~$CLr$.

In coordinates centered at~$b$, let~$w_n$ denote the near part restricted to~$[-\pi,\pi]$ and extended by zero. On~$|x|\le 2d$ the near strain minus~$g(x)$ equals~$H_\R(w_n-v)(x)$ plus a smooth error bounded together with its first derivative by~$CLd$. In fact~$|x-y|\le\pi+2d$ in these coordinates, so $k(x-y)-1/(\pi(x-y))$ and its first derivative are bounded. Since~$w_n-v$ vanishes on~$|y|<d$ and has mass at most~$CLd$, its transform has size~$CL$ at zero and derivative bounded by~$CL/d$ on~$|x|\le d/2$. This proves~\eqref{geom:small} and $|R_*-q_f(b)|\le CL$. By~\eqref{geom:local} the difference~$w_n-v$ has~$L^2$ norm at most~$Cd\sqrt{LY}$, as does~$v$. Using the~$L^2$ Hilbert bound and $\int |v|\le CYd^2$ for the remaining bounded terms proves~\eqref{geom:product}.

For the increment of the near velocity we use its logarithmic kernel. The chord ratio in the logarithm is bounded in both directions by the triangle inequality, giving for~$|x|\le 32d$ the absolute kernel bound
\begin{equation*}
 C\left(1+\log\left(1+\frac{Cd}{\operatorname{dist}_\T(y,0)}\right)
          +\log\left(1+\frac{Cd}{\operatorname{dist}_\T(y,x)}\right)\right)\,.
\end{equation*}
The same estimate with ordinary distances applies to the line potential~$V$. The near mass is at most~$CLd$ and the local supremum is at most~$CLp$ by~\eqref{geom:local}. Split each logarithm at distance~$d/(1+p)$ from its center. Outside use the mass bound. Inside, the integral of the logarithm alone is at most $Cd(1+\log(1+p))/(1+p)$, so the supremum bound suffices. The far velocity differs from its linear increment~$xq_f(b)$ by at most~$CLd$ on this range by the derivative estimate above. Together these bounds prove~\eqref{geom:increment}.

The minimum of the two adjacent lengths is locally Lipschitz in time. At almost every time it has the derivative of a minimizing length. For the corresponding neighboring endpoint at~$b+x_*$, where~$x_*=\pm32d$, this gives~$d'/d=U(x_*)/x_*$. Applying~\eqref{geom:increment} yields
\begin{equation}\label{geom:rate}
 |d'/d-R_*|\le CL(1+\log(1+p))\,.
\end{equation}
The estimate controls the difference even when the far field contributes a large value to~$R_*$.

\emph{Differentiating the localized moment.}
As in~\eqref{diffm}, differentiate in coordinates moving with~$b$, this time including the changing radius. With $\Theta(x)=\theta(x/d)$ and~$Z_b(x)=U(x)-V(x)$, the result after subtracting the linear field is
\begin{equation}\label{geom:derivative}
\begin{aligned}
 \mathcal M_b'-2s_b q(b)-J(v)
 &=\int_\R\frac{\sg x}{x^2}
   \big[(R(x)-R_*)v(x)-(Z_b(x)-xR_*)v'(x)\big]\,dx\\
 &\quad+\int_\R\frac{\sg x}{x^2}
   \big(U(x)-xd'/d\big)\Theta'(x)w(b+x)\,dx\,.
\end{aligned}
\end{equation}
The slope term follows from the identity preceding~\eqref{decomp}. In the second integral the terms~$xR_*$ from~$U(x)$ and~$xd'/d$ cancel. Here~$\Theta'$ denotes the spatial derivative, so~$\partial_t\Theta=-(xd'/d)\Theta'$. The finite parts are locally absolutely continuous by the arguments used in~\eqref{flux} and~\eqref{diffm}. More precisely, the radii are locally Lipschitz and locally bounded away from zero, and near the center the moving time derivative of the profile is~$O(x^2)$ because its slope is constant. Thus the displayed derivative holds almost everywhere.

On~$|x|<d/2$ the cutoff is constant. By~\eqref{geom:small} and~$Z_b'=R$, the integral over this region is bounded by
\begin{equation*}
 \frac{CL}{d}\int_{|x|<d/2}
      (|v(x)|/|x|+|v'(x)|)\,dx\le CLY
\end{equation*}
by~\eqref{geom:linear}--\eqref{geom:local}. On~$d/2\le|x|\le2d$ the first term is bounded by~$CLY$ by~\eqref{geom:product}. For both velocity terms use~\eqref{geom:increment}--\eqref{geom:rate}. By~\eqref{geom:local},
\begin{equation*}
 \int |v'|+\int|\Theta'(x)w(b+x)|\,dx
 \le C\min(Yd,\sqrt{YLd})=CYd\min(1,1/p)\,.
\end{equation*}
The velocity terms are therefore bounded by
\begin{equation*}
 CLY(1+\log(1+p))\min(1,1/p)\le CLY\,.
\end{equation*}
We have proved $|\mathcal M_b'-2s_bq(b)-J(v_b)|\le CLY$ uniformly in the lengths of all arcs.

\emph{Continuation and the lower bound.}
In~\eqref{geom:localized} and~\eqref{geom:derivative} the singular terms combine to give~\mbox{$I(v_b)-cJ(v_b)\le0$} by~\eqref{reserve}. The sum of the absolute endpoint fluxes is at most~$CY$ by~\eqref{geom:global}. Differentiating~\eqref{geom:energy} gives
\begin{equation}\label{geom:closure}
                       Y'\le C L Y\,.
\end{equation}
If~$L_-$ is integrable, then~$L$ is integrable by~\eqref{geom:down}. Gronwall's inequality bounds~$Y$ up to~$T$, and~\eqref{geom:coercivity} bounds the~$H^3$ norm. The solution therefore continues smoothly. Conversely, smooth extension bounds~$L\le1+2W$.

At a finite maximal time~$T$ the energy~$Y$ is unbounded. Since~$L\le CY$, we have~$Y'\le CY^2$. Choose~$t_n\uparrow T$ with~$Y(t_n)\to\infty$. Integrating~$(1/Y)'\ge-C$ from~$t$ to~$t_n$ and taking the limit gives~$Y(t)\ge1/{(C(T-t))}$. Integrating~\eqref{geom:closure} now yields
\begin{equation*}
 \log\frac{1}{C(T-t)}\le\log Y(t)\le\log Y(0)+33C\int_0^t L_-(s)\,ds
\end{equation*}
by~\eqref{geom:down}. This proves~\eqref{geom:necessary}. The claims for~$M/\Delta$ follow from~$L\le1+32M/\Delta$.
\end{proof}

\section{Continuation by the strain at downward transitions}\label{strain:section}

We next control the averages in~\eqref{geom:observables} by the pressure at the downward endpoints. A Fourier representation of the pressure controls increments of both the velocity and its Hilbert transform. The strain equation then gives the required time estimate. The mean is arbitrary throughout this section.

\begin{theorem}[Finite sign partition]\label{thm}
Let~$\omega$ be a smooth solution of~\eqref{dg} on~$[0,T)$ with~$T<\infty$. Suppose there are distinct cyclically ordered material zeros
\begin{equation*}
 a_1,b_1,\ldots,a_N,b_N,\qquad N\ge1\,,
\end{equation*}
with~$\omega\le0$ on~$(a_j,b_j)$ and~$\omega\ge0$ on~$(b_j,a_{j+1})$, indexed cyclically. The solution extends smoothly past~$T$ if and only if
\begin{equation}\label{hyp}
 \int_0^T\sum_{j=1}^N |q(t,a_j(t))|\,dt<\infty\,.
\end{equation}
\end{theorem}

\begin{proof}
Necessity follows from smooth extension. For sufficiency write~$m=(2\pi)^{-1}\int_\T\omega$ and~$f=Hu$, so~$f_x=m-\omega$. The mean is constant since~$\frac{d}{dt}\int_\T\omega=2\int_\T\omega H\omega=0$.

\emph{The pressure at a zero.}
Write~$u(x)=\sum_{n\in\mathbb Z}u_n e^{inx}$. We use the case~$p=2$ of the Fourier identity of Bauer, Kolev and Preston~\cite[Theorem~17]{BKP}. For~$a\in\T$ put
\begin{equation*}
 T_k(a)=\sum_{n\ge k}u_n e^{ina},\qquad
 P_a=2\sum_{k\ge1}(2k-1)|T_k(a)|^2\,.
\end{equation*}
Along the zeros~$a_j$ write~$q_j=q(t,a_j)$ and~$P_j=P_{a_j}$. Then
\begin{equation}\label{strain:ode}
                     q_j'=\tfrac12(q_j^2+m^2)-P_j\,.
\end{equation}
Indeed, the analytic boundary value~$\omega+iH\omega$ has constant Fourier coefficient~$m$. Squaring it gives $H(\omega H\omega)=(q^2-\omega^2+m^2)/2$ since the constant coefficient of the square is~$m^2$. Applying~$H$ to~\eqref{dg} and using $Hu_{xx}=-\omega_x$ gives
\begin{equation*}
 (\partial_t+u\partial_x)q=\tfrac12(q^2-\omega^2+m^2)-P,
 \qquad P=-uu_{xx}-H(uHu_{xx})\,.
\end{equation*}
To verify the normalization, expand~$P$ in Fourier modes. The ordered pair~$(j,\ell)$ contributes~$\ell^2(1-\sg(j+\ell)\sg(\ell))u_j u_\ell$ to the coefficient of frequency~$j+\ell$. Terms with frequencies of the same sign vanish. Pairing the two orders of~$(n,-k)$ for~$n,k\ge1$ gives
\begin{equation*}
 P(a)=2\sum_{n,k\ge1}\min(n,k)^2u_n\overline{u_k}e^{i(n-k)a}
     =P_a\,,
\end{equation*}
where the last equality uses $\min(n,k)^2=\sum_{\ell=1}^{\min(n,k)}(2\ell-1)$. Evaluating on a material zero proves~\eqref{strain:ode}.

\emph{Velocity increments and the primitive of the mean-zero part.}
Take~$Y$ from~\eqref{geom:energy}, $\Delta=\min_i\ell_i$, and set
\begin{equation*}
 Z_*=\sqrt{\log(e+Y+\Delta^{-1})}\,.
\end{equation*}
At any point~$a$, for $\Delta/32\le r\le\pi$ and $\operatorname{dist}_\T(x,a)\le 33r$, we claim
\begin{equation}\label{strain:trace}
 |u(x)-u(a)|+|f(x)-f(a)|\le Cr(1+\sqrt{P_a}\,Z_*)\,.
\end{equation}
To prove this estimate, define
\begin{equation*}
 A(\zeta)=\sum_{n\ge1}u_ne^{ina}\zeta^n,\qquad
 S(\zeta)=\frac{A(1)-A(\zeta)}{1-\zeta}
         =\sum_{n\ge0}T_{n+1}(a)\zeta^n\,.
\end{equation*}
The definition of~$P_a$ gives~$\sum_{n\ge0}(n+1)|T_{n+1}(a)|^2\le P_a/2$. For~$|\zeta|<1$, Cauchy--Schwarz yields
\begin{equation*}
 |S(\zeta)|^2\le\frac{P_a}{2}\sum_{n\ge0}\frac{|\zeta|^{2n}}{n+1}
 \le CP_a\log\frac{e}{1-|\zeta|}\,.
\end{equation*}
Let~$\mathsf P_\tau$ denote the Poisson operator with multiplier~$e^{-\tau|n|}$. Since~$u$ has mean zero,
\begin{equation*}
 2 A(e^{-\tau+i(x-a)})=(\mathsf P_\tau u)(x)+i(\mathsf P_\tau f)(x),\qquad
 \partial_\tau\mathsf P_\tau u=\mathsf P_\tau(\omega-m),\qquad
 \partial_\tau\mathsf P_\tau f=\mathsf P_\tau q\,.
\end{equation*}
Choose~$\tau=r/(4+Y)$ and $\zeta=e^{-\tau+i(x-a)}$. By~\eqref{geom:global} the radial error in the two components is bounded by~$C\tau Y\le Cr$. Also~$|1-\zeta|\le34r$ and $\log(e/(1-|\zeta|))\le C Z_*^2$. Comparing~$A(\zeta)$ with~$A(1)$ proves~\eqref{strain:trace}.

\emph{Control of averages and arc lengths.}
Fix a ball~$B(z,r)$ used in~\eqref{geom:observables}. If~$z\in Z_-$, take~$a=z$. Otherwise the shorter adjacent arc has a downward endpoint~$a$ with $\operatorname{dist}_\T(a,z)\le32r$. Consequently~\eqref{strain:trace} bounds~$|f(x)-f(a)|$ throughout the ball. On each subinterval~$[x,y]$ of the ball within a single sign sector,
\begin{equation*}
 \int_x^y|\omega|=\left|\int_x^y\omega\right|
 \le |m|(y-x)+|f(x)-f(a)|+|f(y)-f(a)|
\end{equation*}
by~$f'=m-\omega$, with lengths measured on a lift. At most~$2N+1$ such subintervals suffice. Also, every arc of minimal length in the partition has a downward endpoint, and its length derivative is a velocity difference. Applying~\eqref{strain:trace} again with~$r=\Delta$ gives, almost everywhere,
\begin{equation}\label{strain:combined}
 L+\frac{|\Delta'|}{\Delta}
       \le C\left(1+Z_*\sum_j\sqrt{P_j}\right)\,.
\end{equation}
The constant may also depend on~$|m|$. At differentiability times,
\begin{equation*}
 Z_*'=\frac{Y'-\Delta'/\Delta^2}{2Z_*(e+Y+\Delta^{-1})}
 \le\frac{CL+|\Delta'|/\Delta}{2Z_*}
\end{equation*}
by~\eqref{geom:closure}. Since~$Z_*\ge1$, inequality~\eqref{strain:combined} yields
\begin{equation}\label{strain:Z}
                     Z_*'\le C\left(1+\sum_j\sqrt{P_j}\right)\,.
\end{equation}

\emph{Closing the estimate on a short final interval.}
To estimate the time integral of~$\sqrt{P_j}$ using only~\eqref{hyp}, we divide~\eqref{strain:ode} by~$1+|q_j|$. Set $G(s)=\sg(s)\log(1+|s|)$, so~$G'(s)=1/(1+|s|)$. For~$0<t_0<t<T$ we obtain from~\eqref{strain:ode}
\begin{align*}
 \int_{t_0}^t\frac{P_j}{1+|q_j|}\,ds
 &=G(q_j(t_0))-G(q_j(t))
  +\frac12\int_{t_0}^t\frac{q_j^2+m^2}{1+|q_j|}\,ds\\
 &\le C(t_0)+C Z_*(t)^2\,.
\end{align*}
Indeed $|q_j(t)|\le C Y(t)$ by~\eqref{geom:global}. The constant multiplying~$Z_*^2$ is independent of~$t_0$. Put $\eta(t_0)=\sum_j(\int_{t_0}^T(1+|q_j|)\,ds)^{1/2}$. Cauchy--Schwarz in time and~\eqref{strain:Z} imply
\begin{equation*}
 Z_*(t)\le C_1(t_0)+C_2\eta(t_0) Z_*(t)\,.
\end{equation*}
By~\eqref{hyp},~$\eta(t_0)\to0$ as~$t_0\uparrow T$. Fix~$t_0$ with~$C_2\eta(t_0)<1/2$. This bounds~$Z_*$ and hence~$Y$ up to~$T$. By~\eqref{geom:coercivity} the~$H^3$ norm stays bounded, which gives smooth continuation.
\end{proof}

\begin{remark}
Equation~\eqref{strain:Z} also gives smooth continuation directly if $\int_0^T\sum_j\sqrt{P_j}\,dt<\infty$. In fact at a finite maximal time
\begin{equation*}
 \int_0^t\sum_j\sqrt{P_j(s)}\,ds
       \ge c_2\sqrt{\log(1/(T-t))}-C_2
\end{equation*}
for~$t$ sufficiently close to~$T$, by $Y(t)\ge1/(C(T-t))$ from the proof of Theorem~\ref{geom:theorem}.
\end{remark}

\section{Global solutions for weak sign arcs}\label{application}
We return to mean-zero data. In this case~$f=Hu$ is the mean-zero primitive of~$-\omega$. If a downward endpoint stays at a global minimum of~$f$, a moment centered there bounds its strain. The argument uses only the inequality~$f(t,x)\ge f(t,a(t))$ and allows other points to attain the same minimum. Write~$\Lambda=H\partial_x$ and~$B=\max f-\min f$.

\begin{lemma}\label{atmin}
Let~$\omega$ be a smooth mean-zero solution on~$[0,T)$ with~$T<\infty$. Suppose a material zero~$a(t)$ minimizes~$f(t,\cdot)$ throughout this interval. Then~$q_a(t)=q(t,a(t))$ and~$B(t)$ are bounded on~$[0,T)$.
\end{lemma}
\begin{proof}
We may assume the solution is nontrivial. In coordinates moving with~$a$ write~$w(x)=\omega(a+x)$,~$U(x)=u(a+x)-u(a)$ and $\Omega(x)=f(a+x)-f(a)$. Then~$0\le\Omega\le B$,~$\Omega'=-w$ and~$w_t=(Hw)w-Uw'$. For~$3/2\le\beta<2$ let
\begin{equation*}
 Q_\beta=-\int_{-\pi}^{\pi}\sg(x)w(x)|\cot(x/2)|^\beta\,dx,\qquad
 h(r)=\Omega(2\operatorname{arccot}r)+\Omega(-2\operatorname{arccot}r)\,.
\end{equation*}
The cotangent kernel and integration by parts give
\begin{equation*}
 Q_\beta=\beta\int_0^\infty r^{\beta-1}h(r)\,dr,\qquad
 2\pi q_a=\int_0^\infty h(r)\,dr\,.
\end{equation*}
In particular~$q_a>0$. Since~$0\le h\le2B$, integrating $h(r)(\int_0^r h(s)\,ds)^{\beta-1}$ yields
\begin{equation}\label{interpolate}
 (2\pi q_a)^\beta\le (2B)^{\beta-1}Q_\beta\,.
\end{equation}
The static estimate in~\cite[Proposition~5.5, (47)]{Sun} applies to every smooth mean-zero profile with~$w(0)=0$ and~$\Omega\ge0$. At each time it gives
\begin{equation*}
 Q_\beta'\le C_1(2-\beta)(B^2+Q_\beta^2)\,.
\end{equation*}
The functional on the left of the cited inequality is the integral defining~$Q_\beta$ with~$w$ replaced by~$(Hw)w-Uw'$. On compact time intervals of smooth existence the time derivative of~$w$ is~$O(|x|)$ near zero, justifying differentiation for fixed~$\beta<2$.

To bound~$B$ we compare the flux potential at a minimum and at a maximum. Let~$R=\tfrac12\Lambda^{-1}(q^2-\omega^2)$ with zero mean. This is well defined since~$\|q\|_2=\|\omega\|_2$. As~$\partial_x\Lambda^{-1}=-H$, the Hilbert identity in Section~\ref{strain:section} gives~$R_x=\omega q$. Differentiating~$(\partial_t+u\partial_x)f$ in space gives~$-2\omega q$, and averaging fixes the constant. Thus
\begin{equation*}
 (\partial_t+u\partial_x)f=\langle f\Lambda f\rangle-2R\,,
\end{equation*}
where~$\langle\cdot\rangle$ is the spatial mean. At any extremum~$z$ we have~\cite[(12)--(13)]{Sun}
\begin{equation*}
 R(z)=\frac1{2\pi^2}\iint_{(0,2\pi)^2}
 [f(z+x)-f(z)][f(z+y)-f(z)]\,k((x-y)/2)\,dx\,dy\,,
\end{equation*}
where~$k(v)=(\sin v-v\cos v)/(4\sin^3 v)$ for~$0<|v|<\pi$ and~$k(0)=1/12$. We use the pointwise bounds~\cite[(27)]{Sun}
\begin{equation*}
 k(v)\ge1/12,\qquad
 k((x-y)/2)\sin^2(x/2)\sin^2(y/2)\le1/2\quad(0<x,y<2\pi)\,.
\end{equation*}
Set~$D_*=-\min f$. Since~$\int_0^{2\pi}\Omega(x)\csc^2(x/2)\,dx=4\pi q_a$ and~$\int_0^{2\pi}\Omega(x)\,dx=2\pi D_*$, we have~$D_*\le2q_a$. The upper kernel bound gives~$R(a)\le4q_a^2$. At any maximum~$z$ the integral of~$f(z)-f(z+x)$ is~$2\pi(B-D_*)$, so the lower bound gives~$R(z)\ge(B-2q_a)_+^2/6$, where~$s_+=\max(s,0)$.

The function~$B(t)=\max_x\Omega(t,x)$ is locally Lipschitz. At any time of differentiability, evaluating both one-sided difference quotients at a fixed maximizer gives~$B'=\partial_t\Omega$ there. Since~$f_x$ vanishes at both extrema,~$B'=2(R(a)-R(z))$. Thus, for almost every~$t$,
\begin{align*}
 B'&\le8q_a^2-\tfrac13(B-2q_a)_+^2
 \le\tfrac{28}{3}q_a^2-\tfrac16 B^2\\
 &\le-c_0 B^2+C_0Q_\beta^2\,.
\end{align*}
Here~$(B-2q_a)_+^2\ge B^2/2-4q_a^2$. In the last step,~\eqref{interpolate} and Young's inequality bound~$q_a^2$ by~$\varepsilon B^2+C_\varepsilon Q_\beta^2$ uniformly for~$3/2\le\beta<2$.

Put~$\delta=2-\beta$ and~$H_\beta=Q_\beta+\lambda\delta B$ with~$\lambda\ge C_1/c_0$. Then~$H_\beta'\le C_*\delta H_\beta^2$. The slope at the material zero is constant. Writing~$\gamma=-\omega_x(t,a(t))\ge0$ gives~$h(r)=4\gamma r^{-2}+O_t(r^{-3})$ as~$r\to\infty$. Consequently, $\delta H_\beta(t_0)\to8\gamma$ at each fixed regular time~$t_0$. Choose~$t_0<T$ so that~$4C_*\bigl(8\gamma{+}1\bigr)(T-t_0)<1$, then fix~$\beta$ with~$\delta H_\beta(t_0)\le2(8\gamma+1)$. Scalar comparison gives~$H_\beta(t)\le2H_\beta(t_0)$ on~$[t_0,T)$. This controls~$B$ and, by~\eqref{interpolate},~$q_a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{global}]
The two weak signs are preserved on the corresponding material arcs. Since~$f_x=-\omega$, the transported point~$a(t)$ stays a global minimum, even when it belongs to a zero interval. If the maximal smooth time were finite, Lemma~\ref{atmin} would bound~$q_a$ up to that time. Theorem~\ref{thm} with~$N=1$ would then extend the solution, a contradiction. The datum~$-\omega_0$ also satisfies~\eqref{weak} with the two endpoints interchanged. Applying the forward result to these data and reversing time and sign gives the backward solution. Uniqueness follows from smooth local well-posedness.
\end{proof}

For more than two arcs, symmetry can force all downward endpoints to attain the same minimum.

\begin{theorem}[Several equal minima]\label{equal}
Let~$\omega_0\in C^\infty(\T)$ have mean zero and admit the alternating weak sign partition of Theorem~\ref{thm} at time zero. Let~$f_0$ be the mean-zero primitive of~$-\omega_0$. If a group of circle isometries preserving~$f_0$ acts transitively on the downward endpoints, the solution is smooth for all~$t\ge0$.
\end{theorem}
\begin{proof}
For~$g(x)=\epsilon x+c$ with~$\epsilon=\pm1$, the fields~$\epsilon\omega(t,gx)$ and~$\epsilon u(t,gx)$ solve~\eqref{dg}. Indeed,~$H$ commutes with translations and anticommutes with reflection. Invariance of~$f_0$ gives~$\epsilon\omega_0(gx)=\omega_0(x)$. By uniqueness the symmetry persists, so~$f(t,gx)=f(t,x)$ by the mean-zero normalization, and the flow commutes with~$g$.

The primitive is monotone on every sign arc. At least one downward endpoint therefore minimizes it. Transitivity makes every downward endpoint a global minimum throughout the lifespan. At a finite maximal time Lemma~\ref{atmin} would bound all their strains, contradicting Theorem~\ref{thm}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{both}]
Translation places the axis at zero. When the vorticity has one weak sign on a half-period, Theorem~\ref{global} applies. For the orientation in~\eqref{class} we use Theorem~\ref{main}. For the reverse orientation the two downward transitions at~$\pm b_0$ are interchanged by reflection, which preserves the even primitive~$f_0$. Thus Theorem~\ref{equal} applies. The same forward conclusions hold for the negated data, giving both time directions.
\end{proof}

\subsection{Positive strain at an interior contact}
Take~$c=3/4$ and
\begin{equation*}
 \omega_0(x)=-\sin x(\cos x-c)^2,\qquad
 f_0(x)=-\tfrac13(\cos x-c)^3-\tfrac c2-\tfrac{c^3}3\,.
\end{equation*}
The mean of~$f_0$ is zero. The strict changes of sign occur at~$0,\pi$, while~$\pm\arccos c$ are contacts. Direct Fourier expansion gives
\begin{equation*}
 q_0(x)=(c^2+1/4)\cos x-c\cos2x+\tfrac14\cos3x\,.
\end{equation*}
At either contact,~$q_0=c/2=3/8$, whereas~$q_0(0)=5/16$. The difference between the value of~$f_0$ at a contact and its minimum is~$(1-c)^3/3=1/192$. Thus even for two weak sign arcs the strain at an interior contact can exceed the strain at the downward endpoint.

For an asymmetric example, fix a nonzero smooth bump supported in a closed subarc of~$(\arccos c,\pi)$ and add a small nonzero multiple of it to~$f_0$. Subtract the new mean. The derivative stays positive on the support, and the strict strain inequalities persist by continuity in the scalar parameter. Any reflection symmetry of the perturbed primitive would have to fix its unique minimum at~$0$, which is impossible for this one-sided perturbation.

\subsection{Four arcs without symmetry}
The proof of Theorem~\ref{main} allows the two local minima to change their relative order. Two steps depend on reflection. In Section~\ref{sec:moment} reflection determines the sign of the exterior contribution to the truncated moment. In Section~\ref{sec:image} it expresses the reflected interaction as a quadratic form in a single profile. For four arcs without symmetry, Theorems~\ref{geom:theorem} and~\ref{thm} still give continuation criteria. These estimates leave open whether the integrals can diverge in finite time.

\printbibliography

@article{BKP,
  author       = {Bauer, Martin and Kolev, Boris and Preston, Stephen C.},
  title        = {Geometric investigations of a vorticity model equation},
  journaltitle = {J. Differential Equations},
  date         = {2016},
  volume       = {260},
  number       = {1},
  pages        = {478--516},
  doi          = {10.1016/j.jde.2015.09.030},
}

@article{Chen,
  author       = {Chen, Jiajie},
  title        = {On the regularity of the {De Gregorio} model for the {3D Euler} equations},
  journaltitle = {J. Eur. Math. Soc.},
  date         = {2025},
  volume       = {27},
  number       = {4},
  pages        = {1619--1677},
  doi          = {10.4171/JEMS/1399},
}

@article{DG,
  shorthand    = {DG90},
  author       = {{De Gregorio}, Salvatore},
  title        = {On a one-dimensional model for the three-dimensional vorticity equation},
  journaltitle = {J. Statist. Phys.},
  date         = {1990},
  volume       = {59},
  number       = {5--6},
  pages        = {1251--1263},
  doi          = {10.1007/BF01334750},
}

@misc{HQS,
  author       = {Hou, Thomas Y. and Qin, Xiang and Song, Peicong},
  title        = {The periodic generalized {Constantin--Lax--Majda} equation {II}: Global regularity and singularity formation},
  date         = {2026-11-26},
  eprinttype   = {arxiv},
  eprint       = {2611.36523v1},
  eprintclass  = {math.AP},
}

@article{JSS,
  author       = {Jia, Hao and Stewart, Samuel and Šverák, Vladimír},
  title        = {On the {De Gregorio} modification of the {Constantin--Lax--Majda} model},
  journaltitle = {Arch. Ration. Mech. Anal.},
  date         = {2019},
  volume       = {231},
  number       = {2},
  pages        = {1269--1304},
  doi          = {10.1007/s00205-018-1298-1},
}

@misc{Sun,
  author       = {Sun, Zhenyu},
  title        = {Global regularity for periodic {De Gregorio} flows with a unique zero of positive strain},
  date         = {2026},
  howpublished = {Preprint, \href{https://hexagonmath.org/2612.00816v1}{Hexagon 2612.00816v1}},
}
\end{document}